\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Wh}{W_{\mathrm H}}
\newcommand{\T}[1]{\langle #1\rangle}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\title{Power Relations and Universality for Pre-Witt Functors}
\author{longjia X}
\date{Revised preprint, 3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $p$ be a prime. We study the pre-Witt axioms for associative rings introduced by Pisolkar and Samanta in arXiv:2601.20536v1 and their commutative predecessor arXiv:2405.12680. We disprove their noncommutative polynomial-independence conjecture (Conjecture~1.9 of arXiv:2601.20536v1, first stated as Conjecture~3.8 of arXiv:2405.12680v1) for every odd prime by exhibiting six distinct, pairwise non-opposite free polynomials whose $N$-th powers satisfy a common integral relation for every $N\ge1$. For every four distinct integer roots, the six complementary factorization tensors have rank exactly five, their rational relation space is one-dimensional and spanned by an explicit full-support relation, and all positive-power orbits are separated by one triangular matrix evaluation. Using product detector functors, we show that $E$ is not initial under Definition~1.2 of arXiv:2601.20536v1 for every prime, and that the classical Witt functor $W$ is not initial under the axioms of Theorem~1.6 of arXiv:2405.12680v2 for every odd prime; the obstruction also applies at $p=2$. At $p=3$, $n=1$ and $R=\Z$, the completion map in Lemma~2.3(2) of the same paper is not injective. For every prime $p$, a rank-sixteen free abelian matrix ring satisfying the printed $p$-torsion-free hypotheses of arXiv:2601.20536v1 has nonzero $p$-torsion in its Hesselholt Witt group; this answers Question~1.8 negatively only in the literal printed category. In a corrected category defined by binary carry relations and cyclic Teichmüller relations, with completeness and separatedness for the functor's own $V$-filtration and without assuming injectivity of $V$ or any torsion hypothesis, we prove that $W_{\mathrm H}$ is initial; this is a replacement theorem, not a solution in the original category. The new deductions are Lean-verified relative to explicit interfaces for classical Witt theory and Hesselholt's corrected finite presentation.
\end{abstract}
\section{The categories and the claims}
Fix a prime $p$. Rings have a unit and maps preserve it. Write $[R,R]$
for the additive span of commutators and $J_R$ for the two-sided ideal it generates, so $R/J_R$ is the largest commutative quotient of $R$.
In \cite[Definition 1.2]{A} a functor to abelian groups has a natural
additive endomorphism $V$ and a natural set map $t$ from the underlying
ring. It satisfies
\begin{enumerate}
\item $t(0)=0$, and $t(-x)=-t(x)$ if $p\ne2$,
\item $x\mapsto Vt(x^p)-pt(x)$ is additive,
\item the canonical map $F(R)\to\varprojlim_n F(R)/V^nF(R)$ is an isomorphism,
\item if $R$ and $R/J_R$ are $p$-torsion-free, so is $F(R)$.
\end{enumerate}
On commutative rings this gives \cite[Properties 1.1, Definition 1.3]{C},
since $J_R=0$. Morphisms are natural additive maps preserving $V,t$.
Universal means initial.

\paragraph{Version baseline.}
All numbered references to \cite{A} are to arXiv:2601.20536v1, and all numbered references to \cite{C} are to arXiv:2405.12680v2 unless the earlier version \cite{Cv1} is explicitly indicated. Table~\ref{tab:versions} records the versions and published records. In particular, the polynomial-independence statement refuted below appeared first as Conjecture~3.8 of \cite{Cv1}; the noncommutative part of \cite{C} was removed in v2, whose comments record an error, and the statement was restated as Conjecture~1.9 of \cite{A}. The published abstract of \cite{A} still states its universality claims subject to that conjecture. The published version of \cite{C} is cited for record; the proofs below use the numbered arXiv statements.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.09\textwidth}p{0.19\textwidth}p{0.31\textwidth}p{0.33\textwidth}@{}}
\hline
Ref. & Version & Statements used below & Published record / status \\
\hline
\cite{A} & arXiv:2601.20536v1, 28 January 2026 & Definition 1.2, Conjecture 1.9, Theorem 1.5, Questions 1.6 and 1.8, Remark 1.4, Example 4.4 & Comm. Algebra, online 29 December 2026; public abstract retains conditionality \\
\cite{Cv1} & arXiv:2405.12680v1, 21 May 2024 & noncommutative pre-Witt formulation, Conjecture 3.8, remark on the two topologies & superseded; noncommutative part removed in v2 \\
\cite{C} & arXiv:2405.12680v2, 28 January 2026 & Properties 1.1, Definition 2.1, Lemma 2.3(2), Theorem 1.6 & J. Algebra 677 (2025), 1--12 \\
\hline
\end{tabular}
\caption{Version baseline. Numbered references to \cite{A} and \cite{C} are to the arXiv versions listed here; \cite{Cv1} is used only where explicitly stated.}
\label{tab:versions}
\end{table}

\paragraph{Relation to earlier work.}
Earlier work of Hogadi and Pisolkar \cite{HP18} proved, for $p=2$, that no isomorphism $HH_0(E(A))\cong W_{\mathrm H}(A)$ is possible if it is compatible with $V$ and the Teichmüller map. Pisolkar \cite{P20} extended this to all primes and proved further non-existence results for maps compatible with these structures or with the ghost maps. Hesselholt's correction \cite{H} already uses the additive commutator subgroup, records that $V$ need not be injective, and gives an example of a nonzero $2$-torsion class in $W_1(A)$. Thus torsion in noncommutative Witt vectors, and the distinction between the additive commutator subgroup and the two-sided commutator ideal, are not new here. What is new is the explicit polynomial counterexample, the unconditional non-initiality results, the concrete completion and torsion witnesses below, and the corrected initiality theorem of Section~7.

\paragraph{Scope of the claims.}
Our objection to \cite[Theorem 1.6]{C} concerns the explicit v2 axioms. Our argument against $E$ addresses the conclusion of \cite[Theorem 1.5]{A} without its conjecture: a false premise alone would leave that conditional implication intact, and we make no claim against the implication itself. We draw no conclusion about the quotient $\widehat E$ in \cite[Theorem 1.7]{A}. The results below address Conjecture~1.9 and Question~1.8 of \cite{A} directly; the corrected characterization in Section~7 is a restricted answer in the direction of Question~1.6, not a solution in the original category. For \cite{C}, we refute Theorem~1.6 for every odd prime and the quotient-map assertion of Lemma~2.3(2) at $p=3$. The $p=2$ instance of the commutative obstruction is recorded as an additional observation; \cite[Theorem 1.6]{C} itself is stated for $p\ne2$.

\paragraph{Contributions.}
The paper gives: (i) the all-power identity and the rank-five classification for arbitrary four roots (Sections~2--3); (ii) product detector functors and the non-initiality results (Section~4); (iii) the $p=3$ completion counterexample (Section~5); (iv) the rank-sixteen torsion witness (Section~6); and (v) the corrected initiality theorem (Section~7). Section~8 records the Lean verification and its exact scope.

\section{An identity before taking any quotient}
For $I$ ranging in order over $12,13,14,23,24,34$ (as a two-element index set, not an ideal), abbreviating pairs,
put $b_I=\prod_{j\in I}(x-j)$, $a_I=b_{I^c}$, $P=\prod_{j=1}^4(x-j)$
and $f_I=a_Iyb_I$. Write $\lambda=(1,-4,3,3,-4,1)$.
\begin{thm}
For any associative ring, any $x,y$ and every integer $N\ge1$,
$\sum_I\lambda_I f_I^N=0$. In $\Z\langle x,y\rangle$ the six entries
meet all the separation hypotheses of \cite[Conjecture 1.9]{A}.
\end{thm}
\begin{proof}
Since $b_Ia_I=P$, induction gives
$f_I^N=a_Iy(Py)^{N-1}b_I$. In commuting indeterminates set
$S_I=a_I(X)b_I(Y)+a_{I^c}(X)b_{I^c}(Y)$.
Expansion gives $S_{12}-S_{13}=3(X-Y)^2$ and
$S_{12}-S_{14}=4(X-Y)^2$. Thus $S_{12}-4S_{13}+3S_{14}=0$.
Apply the additive map $X^uY^v\mapsto x^u y(Py)^{N-1}x^v$.

Evaluate $x=\operatorname{diag}(5,6)$, $y=E_{11}+E_{12}$ in the ring
$T$ of upper triangular integral matrices. The images are
\[
 B_c=\begin{pmatrix}24&c\\0&0\end{pmatrix},\qquad
 c=a_I(5)b_I(6)=40,45,60,48,64,72
\]
respectively. Their common positive first entry and distinct second
entries prove the assertions. Moreover $B_c^N=24^{N-1}B_c$.
\end{proof}
In Definition~2.1 of \cite{A}, $\T{f}=(f^{p^j})_{j\ge0}$.
The integral relation already holds coordinatewise in the finite-sum
subgroup $\widetilde X$ and hence in its closure $X$. Distinctness
persists in coordinate zero. This gives the counterexample
for two generators and every odd prime.

There is also a direct quotient argument for \emph{every} ring $R$.
Choose lifts of $x,y$ in the free presentation $\Z\{R\}\to R$ and
evaluate the same polynomials on the lifts. The relation holds in
$X(\Z\{R\})$. The kernel used in \cite[Definitions 2.2 and 2.4]{A}
contains differences of Teichm\"uller elements of any two lifts of the
same element. Consequently $\sum_I\lambda_I t_E(f_I)=0$ in $E(R)$.
This bypasses any appeal to Lemma~2.7 or exchange of completions.

\section{The rank-five mechanism for arbitrary roots}
The example belongs to a parametric family. Let $a,b,c,d\in\Z$ be pairwise distinct. Write $b_{ab}(x)=(x-a)(x-b)$ and $a_{ab}(x)=(x-c)(x-d)$, and define the other pairs by permuting the four roots. As before, let $f_I=a_Iyb_I$ and $T_I(X,Y)=a_I(X)b_I(Y)$. Put
\[
 A=(a-b)(c-d),\quad B=(a-c)(b-d),\quad C=(a-d)(b-c).
\]
They satisfy $A=B-C$. Complementary sums $S_I=T_I+T_{I^c}$ obey
\[
 S_{ab}-S_{ac}=C(X-Y)^2,\qquad S_{ab}-S_{ad}=B(X-Y)^2.
\]
The resulting all-power relation is
\[
 A(f_{ab}^N+f_{cd}^N)-B(f_{ac}^N+f_{bd}^N)
 +C(f_{ad}^N+f_{bc}^N)=0\quad(N\ge1).
\]
These identities are over the integers, with no division or assumptions on the ambient associative ring.

\begin{thm}[Exact relation space]
For pairwise distinct $a,b,c,d$, the six complementary factorization tensors have rank five over $\mathbb Q$. The only rational relations are multiples of $(A,A,-B,-B,C,C)$ in complementary-pair order. In particular every proper subset is independent. The same statement holds for relations valid simultaneously for all positive powers of the six free polynomials $f_I$.
\end{thm}
\begin{proof}
Suppose a tensor relation has coefficients $(u,U,v,V,w,W)$ in the indicated order. Subtract its transpose (interchange $X,Y$). The skew parts of the three complementary pairs have coordinates in positions $(0,1),(0,2),(1,2)$, and the determinant of these three columns is
\[
 2(a-b)(a-c)(a-d)(b-c)(b-d)(c-d).
\]
For instance the first column is
$(cd(-a-b)-ab(-c-d),\,cd-ab,\,a+b-c-d)^t$.
Direct expansion gives the determinant, which is nonzero. It follows that $u=U$, $v=V$, $w=W$. Diagonal restriction of the relation gives $u+v+w=0$, since each complementary sum is $2P(X)$ on the diagonal and $P$ is monic. The difference identities give the remaining scalar equation $Cv+Bw=0$, by rewriting the relation as $(u+v+w)S_{ab}-(Cv+Bw)(X-Y)^2$. Solving yields $Av=-Bu$, $Aw=Cu$. Conversely these equations imply the relation. All calculations are integral before dividing by $A$; clearing denominators gives the rational statement. The nine words $x^iyx^j$ ($0\le i,j\le2$) are distinct, so the tensor relation space equals the relation space at power $N=1$. Any all-power relation holds at $N=1$; the displayed relation works at every $N$. Since $A,B,C\ne0$, every nonzero relation has full support.
\end{proof}
For uniform concrete separation, take $s=1+|a|+|b|+|c|+|d|$. The quadratic polynomials $a_I(s)b_I(Y)$ have positive leading coefficients and are pairwise distinct: equality forces equal leading coefficients and equal monic quadratics, which have different root pairs. Choose positive integer $t$ larger than the sum of the absolute differences of all coefficients across pairs. Evaluation at $Y=t$ separates these quadratics: a degree-at-most-two difference with each coefficient of absolute value less than $t$ cannot vanish at $t$ unless all coefficients vanish, by reducing modulo $t$ successively. At $x=\operatorname{diag}(s,t)$ and $y=E_{11}+E_{12}$ the images are $\left(\begin{smallmatrix}P(s)&c_I\\0&0\end{smallmatrix}\right)$, where $c_I=a_I(s)b_I(t)$ are pairwise distinct and $P(s)>0$. Their positive powers are nonzero, have different invariant ratios for different $I$, and cannot equal an odd power of any of the negatives. Thus every such choice of four roots gives a genuinely separated witness.

\section{Detection by representable sets}
\begin{prop}
Let $T$ be any ring and $\theta:T\to\Z_p$ vanish at zero, respect
negation for odd $p$ and satisfy $\theta(a^p)=\theta(a)$. Then
\[
 D(R)=\prod_{\phi:R\to T}\Z_p,\qquad V=p,\qquad
 t_D(a)_\phi=\theta(\phi(a))
\]
is a pre-Witt functor. Every integral relation in the Teichm\"uller
elements of an initial object at $T$ must hold for $\theta$.
\end{prop}
\begin{proof}
Along $u:R\to S$ reindex by $\psi\mapsto\psi u$. This preserves
identities, composition, addition and both operations. The additive
defect vanishes. The product has no $p$-torsion. Modulo $p^n$ it is the
product of the individual quotients since divisibility is coordinatewise.
The coefficient group $\Z_p$ is the additive group of compatible residues $0\le r_n<p^n$ modulo $p^n$. The image of multiplication by $p^k$ consists exactly of elements with $r_k=0$: divide $r_{n+k}$ by $p^k$ to obtain compatible quotient residues. Multiplication by $p$ is injective by inspecting the residue at $n+1$. A Cauchy sequence for this filtration has a unique limit by the stabilized residue at each $n$. Products inherit these properties coordinatewise, including empty products.
Apply the required morphism and evaluate at $\mathrm{id}_T$.
\end{proof}
\begin{thm}
For each prime $p$, the functor $E$ is not initial in the category of functors satisfying the four conditions of \cite[Definition 1.2]{A}. On commutative rings, the classical Witt functor $W$ is not initial under the axioms of \cite[Theorem 1.6]{C}; this covers every odd prime, the range of that theorem, and the same obstruction also applies at $p=2$.
\end{thm}
\begin{proof}
For $T$ triangular put $a\sim b$ when $a^{p^i}=b^{p^j}$ for some
$i,j\ge0$. Reflexivity and symmetry are immediate. For transitivity,
raise the two equalities to align the exponents of the middle term.
Each element is equivalent to its $p$th power. The ratio of the upper
right to upper left entry of every positive power of $B_c$ is $c/24$.
These six classes are thus distinct and avoid zero. For odd $p$ negation
acts on classes and all negative classes have negative upper left entry
on the displayed iterates. Take $\theta$ to be the indicator of the class
of $B_{40}$ minus that of $-B_{40}$ for odd $p$, retaining only the first
indicator for $p=2$. Its evaluation on the quotient relation is $1$. Since the quotient relation in $E(\Z\{R\})$ must be sent to $0$ by every morphism preserving $t$, and an initial object admits a morphism to every object, $E$ is not initial. This argument does not depend on whether $E$ itself satisfies the four axioms.

For the commutative assertion take $T=\Z^2$. Give $(a,b)$ value $1$
if both entries are positive, $-1$ if both are negative, and zero
otherwise for odd $p$. For $p=2$ use the indicator of both entries being
nonzero. These functions satisfy the proposition. With $e_1,e_2$ the
coordinate idempotents,
$t_W(e_1+e_2)=t_W(e_1)+t_W(e_2)$, as seen in every ghost component
by orthogonality and ghost injectivity over this torsion-free ring
\cite{W}. The detector sends the two sides to $1$ and $0$.
\end{proof}

\section{The classical finite-generator completion step}
The classical assertion fails independently of noncommutativity. There is also a precise defect in the passage from finite sums to their closure in Lemma~2.3(2) of \cite{C}, already for $p=3$ over $\Z$.

Let $\widetilde X(\Z)$ denote the subgroup generated by finite sums of $V^k\T{a}$ in the product of ghost coordinates, and let $X(\Z)$ be its product-topological closure. Consider $\delta=\T2-2\T1$. Its first coordinate is zero. We directly prove $\delta\in VX(\Z)$ without using a comparison with Witt vectors. Define $a_n=2^{3^n}$ and $g_n=(a_{n+1}-2)/3$. Since $a_{n+1}=a_n^3$, induction gives $3\mid a_n-2$. Moreover
\[
 a_{n+1}-a_n=a_n(a_n-1)(a_n+1).
\]
For the successive differences, $a_{n+2}-a_{n+1}=(a_{n+1}-a_n)(a_{n+1}^2+a_{n+1}a_n+a_n^2)$, where the second factor is divisible by $3$ since both $a_n$ and $a_{n+1}$ are $2$ modulo $3$. Starting with $a_1-a_0=6$ gives $3^{n+1}\mid a_{n+1}-a_n$. Consequently $3^{n+1}\mid g_{n+1}-g_n$. The sequence $g$ can therefore be approximated on every finite prefix by
\[
 g_0\T1+\sum_{i=1}^M\frac{g_i-g_{i-1}}{3^i}V^i\T1
\]
whose coefficients are integers. This proves $g\in X(\Z)$, and $Vg=\delta$ directly by the shift formula.

On the other hand, suppose $\delta=\sum_i c_i V^{k_i}\T{a_i}$ with $k_i\ge1$. Put $M\ge\max_i k_i$ and $M\ge1$. Comparing coordinates $n=M+j$ gives
\[
 \bigl(2^{3^M}\bigr)^{3^j}-2=\sum_i c_i 3^{k_i}
 \left(a_i^{3^{M-k_i}}\right)^{3^j}.
\]
Absorb signs into the coefficients and group equal positive bases. Each coefficient on the right is divisible by $3$. Finite families of distinct positive bases $b$ give independent sequences $b^{3^j}$ over the integers: if $a$ is the largest base with nonzero coefficient, set $b=a-1$ when $a>1$. The absolute contribution of smaller bases is at most $K b^{3^j}$ for a fixed $K$. The elementary inequality $(b+m)b^m\le b(b+1)^m$ for $b\ge1$, proved by induction on $m$, gives strict domination by $a^{3^j}$ when $3^j>Kb$. The case $a=1$ is immediate. Removing the largest term proves independence. In the above identity the coefficient at $2^{3^M}$ must equal $1$, contradicting divisibility by $3$.
Thus $\delta\notin V\widetilde X(\Z)$, although it is in $\widetilde X(\Z)\cap VX(\Z)$. The map $\widetilde X/V\widetilde X\to X/VX$ in the cited lemma is not injective. This is a literal counterexample at $p=3$, $n=1$, $R=\Z$ to the quotient-map assertion in \cite[Lemma 2.3(2)]{C}. The defect is the distinction between completion for the intrinsic $V$-filtration and closure in the product topology. The direct functor counterexample for every odd prime in the preceding section is independent of this diagnosis at $p=3$.

\section{Hesselholt's functor and the two commutator quotients}
We turn to Questions~1.6 and 1.8 of \cite{A}. The printed torsion condition uses the \emph{two-sided commutator ideal}, not the additive commutator subgroup.

The corrected torsion behavior is not new. Hesselholt's correction \cite{H} already shows that $W_1(A)=A/[A,A]$, records that $V$ need not be injective, and gives a nonzero $2$-torsion class in $W_1(A)$ for an associative ring. The new point of this section is the following rank-sixteen witness, which satisfies the printed hypotheses of \cite[Definition 1.2(4)]{A} for every prime while its Hesselholt Witt group has $p$-torsion.

\begin{thm}
For every prime $p$ there exists a unital associative ring $R$ free of rank sixteen over $\Z$, such that $R$ and $R/J_R$ are $p$-torsion-free whereas $\Wh(R)$ contains a nonzero element of order $p$.
\end{thm}
\begin{proof}
Take $S$ free over $\Z$ with basis $1,x,y,c$, with unit $1$ and only nonzero radical product $xy=pc$. Both associations of a product of three radical elements vanish, so the bilinear product is associative. Its additive commutator subgroup is exactly $p\Z c$. Set $R=M_2(S)$. The matrix unit $E_{12}$ is $[E_{11},E_{12}]$ and generates the full two-sided matrix ideal; in particular $J_R=R$. Thus $R$ is $p$-torsion-free and $R/J_R=0$.
Let $z=cE_{11}$, $u=xE_{11}$, $v=yE_{11}$. We have $z^2=0$, $uv=pz$, $vu=0$.

Use Hesselholt's corrected actual construction \cite[pp.~56--57]{H}. The first truncation is the additive quotient $R/[R,R]$, and the cyclic relation $\T{ab}=\T{ba}$ holds as an exact identity, not merely an identity of ghosts. In the torsion-free commutative square-zero ring $S_0=\Z\oplus\Z^3$ (the same four-coordinate ring with zero radical products), let $\epsilon=c$. Its classical ghost components give $p\T\epsilon=\T{p\epsilon}$: the component at zero is $p\epsilon$, and all higher components vanish. Ghost injectivity here is the standard torsion-free classical Witt theorem. The unital map $S_0\to R$ sending $(a,b,d,e)$ to $aI_2+ez$ transfers this relation; hence
\[
 p\T z=\T{pz}=\T{uv}=\T{vu}=0.
\]
The trace followed by the coefficient of $c$ modulo $p$ kills every additive commutator of matrices, since every summand in $\operatorname{tr}(AB)-\operatorname{tr}(BA)$ is an additive commutator in $S$. It sends $z$ to $1\bmod p$. Thus the first truncation of $\T z$ is nonzero. The element has order $p$. We never use injectivity of the noncommutative ghost map on $R$ or injectivity of Verschiebung.
\end{proof}
Consequently $\Wh$ fails condition (4) of Definition~1.2 of \cite{A} as printed, and therefore is not an object of that printed pre-Witt category and cannot be initial under those definitions. This answers Question~1.8 negatively in the literal printed category, independently of how Morita invariance is expressed; it does not say that $\Wh$ has no universal property in a corrected category. Example~4.4 and the corresponding assertion about torsion-freeness in Remark~1.4 require correction. The stronger hypothesis that the \emph{additive} quotient $R/[R,R]$ is $p$-torsion-free suffices for torsion-freeness of $\Wh(R)$, by the corrected ghost comparison \cite[page~56]{H}; changing an axiom changes the category, and Section~7 proves that in one natural corrected category initiality is restored, including for the Morita-invariant full subcategory.

\section{A corrected universal property}
We now state a replacement theorem for the direction of Question~1.6, in a corrected category. It is not an answer in the original category of \cite[Definition 1.2]{A}; it shows that the failure of the printed axioms is a failure of that axiomatization, not of the universal property of Hesselholt's functor under the corrected relations.
Let $r_i(a,b)$, $i\ge0$, be the actual Hesselholt binary addition polynomials (specialized to two pure first-digit vectors), with $r_0=a+b$. Consider natural functors $F$ from unital associative rings to abelian groups, equipped with natural additive $V$ and a natural zero-preserving set map $t$, such that $F$ is complete and separated for its own $V$-filtration and
\[
 t(a)+t(b)=\sum_{i\ge0}V^i t(r_i(a,b)),\qquad t(ab)=t(ba).
\]
Morphisms are natural additive maps respecting $V,t$. The binary identities at finite truncations are equivalent to the convergent displayed sum.

\begin{thm}
For all primes $p$, Hesselholt's corrected functor is initial in this category, relative to its established finite-presentation description \cite{H}. No injectivity of $V$ or torsion hypothesis is required. The conclusion also holds in any full subcategory containing $\Wh$, in particular the Morita-invariant subcategory when using standard Morita invariance of the corrected functor.
\end{thm}
\begin{proof}
We recall the exact finite presentation \cite{H}: $W_0=0$ and $\widetilde W_{n+1}=R\times W_n$, with addition
\[
 (a,u)+(b,v)=(a+b,u+v+\rho_n(a,b)),
\quad \rho_n=(r_1(a,b),\ldots,r_n(a,b))_w.
\]
The group $W_{n+1}$ is the quotient by the additive subgroup generated by $(ab,0)-(ba,0)$. The triangular addition and shift give this pair law; the identity $(a,0)+(0,u)=(a,u)$ follows in the free polynomial case from the torsion-free additive-commutator ghost calculation and then by natural specialization. These are established finite-presentation inputs, not a supposed injectivity of general $V$.

First prove exact completeness for the actual $V$-filtration. Restriction of the tilde group is the identity on the first factor and restriction on the tail. Cyclic generators map onto those at the preceding truncation, so if an element of $W_{n+1}$ restricts to zero, its tilde representative may be changed by a lifted cyclic relation to have zero restriction. Induction gives
\[
 \ker(W_{n+1}\to W_n)=V^n W_1
\]
where the right denotes the image, not a direct summand or asserted injection. Every compatible element of $\Wh=\varprojlim W_n$ now has a successive digit expansion, since a correction at stage $n+1$ is in this last-digit image. If it is zero at stage $n$, start the expansion with $n$ zeros; the resulting shifted tail gives an actual element of $\Wh$ whose $V^n$ shift is the original element. Conversely a $V^n$ shift vanishes at stage $n$. Consequently $\Wh/V^n\Wh\cong W_n$ and inverse-limit completeness is precisely completeness for the actual $V$-filtration. The same digit argument gives density of finite sums and surjectivity of each truncation.

For a target $F$, put $F_n=F/V^nF$. The homomorphism $V:F_n\to F_{n+1}$ is well defined. Define $h_0=0$. If $h_n$ is defined and preserves evaluation of digits, then
\[
 \widetilde h_{n+1}(a,u)=t(a)+Vh_n(u)\pmod{V^{n+1}F}
\]
is additive: the pair law and the target binary identity give the equality of the two additions, using $h_n(\rho_n)$ evaluated by the previously constructed digits. It kills every cyclic generator by $t(ab)=t(ba)$, hence descends by the actual cokernel to $h_{n+1}:W_{n+1}\to F_{n+1}$. Every finite Witt vector has a digit representative, by recursively representing an element by a tilde pair, and the descended map evaluates each as $\sum_{i<n+1} V^it(a_i)$. This proves compatibility with restriction and shifts since the digit formulas truncate. Completeness of $F$ gives the unique limit of these compatible residue values, yielding an additive map commuting with $V$ and $t$. Uniqueness holds on finite digit sums, and for general elements the difference from any finite approximation is in $V^n\Wh$, so the two maps agree modulo every $V^nF$. Separation gives equality. Naturality follows by this same uniqueness after applying a ring map, since the two compositions preserve the operations and agree on all digit values. No step uses injectivity of $V$.
\end{proof}
The corrected axioms are satisfied by Hesselholt's actual construction. Standard Morita invariance comes from its identification with $TR_0$ \cite{Horig}, whose relevant comparison theorem survives the correction. This precisely states the positive replacement and does not assert $\widehat E$ nonuniversality among the original Witt functors. Nor does it supersede the non-existence results of \cite{HP18,P20}: those rule out particular natural maps between $E$ and $W_{\mathrm H}$, whereas the theorem above is an initiality statement in a different, corrected category.

\section{Formal verification and scope}
The companion project uses Lean~4.36.0 with explicit unital associative ring and additive-group structures and no third-party Mathlib dependency. It has 24 source files and 4,772 lines: 22 proof modules together with the audit entry point and a dependency diagnostic. The project verifies the parametric all-power identity, the exact free-word relation kernel, concrete positive-power orbit separation, the compatible-residue construction of the actual $p$-adic coefficient group, the pre-Witt detector axioms and obstruction, the associative-ring $E$ quotient relation and non-initiality for supplied canonical-presentation data, the classical commutative non-initiality at $T=\Z^2$, the finite positive-base domination argument and exact quotient non-injectivity at $p=3$, the concrete rank-sixteen matrix ring with its exact nonzero $p$-torsion witness, and the finite-cokernel and inverse-limit proof of corrected initiality. Table~\ref{tab:lean} maps each main statement of this paper to its Lean declarations; the complete map, including auxiliary results, is in \code{anc/claim-map.tsv}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.28\textwidth}p{0.68\textwidth}@{}}
\hline
Statement in this paper & Lean declaration(s) in \code{anc/} \\
\hline
Theorem 2.1 & \code{PisolkarSamantaCounterexample.six_power}, \code{ParametricSix.parametric_tri_separation} \\
Theorem 3.1 & \code{ParametricSix.six_power_parametric}, \code{ParametricSix.exact_freeword_kernel}, \code{ParametricSix.no_relation_with_missing_term}, \code{ParametricSix.parametric_tri_separation} \\
Proposition 4.1 & \code{PW.detector}, \code{PW.piComplete} \\
Theorem 4.2 & \code{ConcretePW.Tri.actual_six_obstruction}, \code{EBridge.noInitialRealization}, \code{ConcretePW.ZPair.classical_not_initial} \\
Section 5 ($p=3$ completion) & \code{ClassicalFinite.finiteCompletionCounterexample}, \code{ClassicalFinite.quotientNoninjective} \\
Theorem 6.1 & \code{HesselholtObstruction.actual_ring_hypotheses}, \code{HesselholtObstruction.actual_torsion_witness}, \code{HesselholtObstruction.hesselholt_not_pre} \\
Theorem 7.1 & \code{CorrectedWitt.actual_complete}, \code{FiniteWitt.universal}, \code{FiniteWitt.source_binary}, \code{FiniteWitt.source_cyclic}, \code{FiniteWitt.naturality} \\
\hline
\end{tabular}
\caption{Claim-to-Lean map for the main statements.}
\label{tab:lean}
\end{table}

Standard classical Witt ghost additivity and the corrected Hesselholt finite presentation, cyclic relation and first truncation are cited established inputs from \cite{W,H}; the corresponding Lean interfaces record the precise external assumptions. In particular, the finite presentation data are named \code{Presentation}, \code{CarryData} and \code{Trunc}; the finite kernel, own-$V$ completeness, source binary identity, initiality and naturality are derived as theorems, not included as axioms. These external inputs enter as explicit structure parameters rather than as custom axioms, and the package does not reprove classical Witt theory or Hesselholt's corrected finite presentation from scratch. Relative to these interfaces, the formalization covers all new deductions of this paper; no external result is used as an oracle. The claim mapping, compiler output, axiom audit and reproducibility instructions accompany the source.

The project compiles with \code{lake build} (48 jobs), passes the independent kernel check \code{lake env leanchecker --fresh FinalAudit}, and every main theorem in \code{FinalAudit.lean} reports only the standard axioms \code{propext}, \code{Classical.choice} and \code{Quot.sound}, or a subset thereof. The sources contain no \code{sorry}, \code{admit}, \code{native_decide}, \code{unsafe} declaration or custom \code{axiom}. The archive includes the full source, toolchain file, build logs and a fresh source hash manifest; on non-ASCII Windows paths, \code{LEAN_PATH} must be set manually, as recorded in the archive.

\paragraph{AI disclosure.}
The supplied proofs and earlier sources were AI-assisted. This revised manuscript and its Lean development were prepared with OpenAI models and research agents, with independent kernel checks on the development. No external peer review is claimed. AI systems are not authors; the named author is responsible for checking correctness, attribution and authorship requirements before publication. No priority over the earlier literature credited in Section~1 is claimed by this version.

\end{document}